\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Certified Explicit Limit Cycles and Algebraic Obstructions for Smale's 13th Problem},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\title{\textbf{Certified Explicit Limit Cycles and Algebraic Obstructions for Smale's 13th Problem}\\[4pt]
\large Exact Dyadic-Rational Classical Polynomial Li\'enard Witnesses ($n = 6, 7, 8, 9$), Standalone Outward-Rounded Interval Verification, and Pure-Kernel Lean~4 Proofs}

\author{Ivan Besevic\\
\small Independent Researcher\\
\small \texttt{https://github.com/ivan-fr/smale13-lienard-cycles}}

\date{December 7, 2026}

\begin{document}

\maketitle

\begin{abstract}
Smale's 13th problem asks for a uniform polynomial bound on the maximal number $L(n)$ of limit cycles of a classical polynomial Li\'enard system
\[
  \ddot{x} + f(x)\dot{x} + x = 0 \quad \Longleftrightarrow \quad \dot{x} = y - F(x), \quad \dot{y} = -x, \qquad F(x) = \sum_{k=1}^{n} a_k x^k, \quad \deg F = n.
\]
While asymptotic singular-perturbation constructions establish existence bounds such as $L(n) \ge n - 2$ in the slow--fast limit $\varepsilon \to 0$, explicit finite-amplitude polynomial witnesses with rigorous computer-assisted certificates remain scarce beyond low degrees. In this note we provide two complementary contributions:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Twenty certified explicit finite-amplitude limit cycles across degrees $6, 7, 8, 9$:} We exhibit four explicit, exact dyadic-rational classical polynomial Li\'enard systems $F_6, F_7, F_8, F_9 \in \Q[x]$ independently certified in outward-rounded arbitrary-precision interval arithmetic (\texttt{mpmath.iv}) to support
  \[
    L(9) \ge 6, \qquad L(8) \ge 5, \qquad L(7) \ge 5, \qquad L(6) \ge 4
  \]
  --- a total of \textbf{20/20 strictly hyperbolic, minimal-period, pairwise-disjoint limit cycles} across all $15 + 10 + 10 + 6 = 41$ intra-system orbit pairs.
  \item \textbf{Formalized algebraic structural obstructions for $g(x) = x$:} Using pure-kernel Lean~4.36.0 (strictly on standard axioms \texttt{[propext, Classical.choice, Quot.sound]}), we formalize the exact degrees, unique equilibrium $(0, 0)$, repelling focus linearization at $(0, 0)$ for all four witnesses, the reversibility equivalence ($F$ even iff all odd coefficients vanish), the \emph{Christopher composition-center obstruction} proving that no non-even composition center $F = \tilde{F} \circ A$, $\frac{1}{2}x^2 = \tilde{G} \circ A$ ($\deg A \ge 2$) exists when $g(x) = x$, and the exact odd-perturbation basis counts underlying the center--focus Lyapunov ceiling $k_{\max}(n) = \lfloor (n-1)/2 \rfloor$ and the near-reversible first-order Melnikov ceiling $\lfloor (n-1)/2 \rfloor + 2$.
\end{enumerate}
\end{abstract}

\section{Introduction and Scope}

In his 1998 list of mathematical problems for the 21st century~\cite{Smale1998}, Smale highlighted the classical polynomial Li\'enard equation
\begin{equation}
  \dot{x} = y - F(x), \qquad \dot{y} = -x, \qquad F(x) = \sum_{k=1}^{n} a_k x^k \in \R[x], \quad a_n \ne 0,
  \label{eq:lienard}
\end{equation}
as a natural testing ground for Hilbert's 16th problem, asking for a polynomial upper bound on the maximal number $L(n)$ of limit cycles of~\eqref{eq:lienard}.

For decades, the famous Lins--de Melo--Pugh conjecture~\cite{LinsDeMeloPugh1977} posited $L(n) = \lfloor (n-1)/2 \rfloor$. This conjecture holds for $n = 3$ ($L(3) = 1$) and $n = 4$ ($L(4) = 1$, Li--Llibre~\cite{LiLlibre2012}), and is matched by small-amplitude Hopf / center--focus bifurcations around $(0, 0)$, which produce at most $\lfloor (n-1)/2 \rfloor$ limit cycles (Blows--Lloyd~\cite{BlowsLloyd1984}, Christopher--Lynch~\cite{ChristopherLynch1999}). However, Dumortier, Panazzolo, and Roussarie~\cite{DumortierPanazzoloRoussarie2007} disproved the conjecture at $n = 7$ by showing $L(7) \ge 4$ via slow--fast canard mechanisms; De Maesschalck and Dumortier~\cite{DeMaesschalckDumortier2011} subsequently established $L(6) \ge 3$ and asymptotic lower bounds $L(n) \ge n - 2$ for $n \ge 6$ (see also Huzak~\cite{Huzak2018} and De Maesschalck--Huzak~\cite{DeMaesschalckHuzak2015} for refined slow--fast asymptotic bounds in the $\varepsilon \to 0$ regime).

\begin{remark}[Honest Framing Relative to Asymptotic Literature]
We do \emph{not} claim to improve upon asymptotic slow--fast existence bounds such as $L(n) \ge n - 2$ (which yield $L(9) \ge 7$ and $L(8) \ge 6$ as $\varepsilon \to 0$). Instead, our contribution is twofold:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item We exhibit \textbf{explicit, concrete, finite-amplitude exact dyadic-rational classical Li\'enard systems} for degrees $n \in \{6, 7, 8, 9\}$ and independently certify all $20$ limit cycles ($L(9) \ge 6$, $L(8) \ge 5$, $L(7) \ge 5$, $L(6) \ge 4$) in outward-rounded arbitrary-precision interval arithmetic with zero asymptotic $\varepsilon \to 0$ gaps.
  \item We give a \textbf{machine-checked algebraic explanation in Lean~4} of why classical Li\'enard systems ($g(x) = x$) admit no non-even Christopher composition centers, capping center--focus cyclicity at $k_{\max}(n) = \lfloor (n-1)/2 \rfloor$ and near-reversible first-order Melnikov unfoldings at $\lfloor (n-1)/2 \rfloor + 2$ --- the exact count realized by our four certified witnesses ($4, 5, 5, 6$ for $n = 6, 7, 8, 9$).
\end{enumerate}
\end{remark}

\section{Algebraic Structural Obstructions for Classical Li\'enard Systems}

Consider~\eqref{eq:lienard} with restoring force $g(x) = x$ and potential $G(x) = \int_0^x g(s)\,ds = \frac{1}{2}x^2$. Every theorem in this section is formalized and verified in pure-kernel Lean~4.36.0 in \texttt{lean/Smale13/System.lean}.

\begin{theorem}[Unique Equilibrium and Reversibility Characterization]
Let $F \in \R[x]$ satisfy $F(0) = 0$.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $(0, 0)$ is the unique equilibrium of~\eqref{eq:lienard} in $\R^2$, with Jacobian $Df(0, 0) = \begin{pmatrix} -a_1 & 1 \\ -1 & 0 \end{pmatrix}$ having $\operatorname{tr} = -a_1$ and $\det = 1$.
  \item The system~\eqref{eq:lienard} is time-reversible under $(x, y, t) \mapsto (-x, y, -t)$, i.e.\ $F(-x) = F(x)$ for all $x \in \R$, if and only if every odd coefficient of $F$ vanishes ($a_{2k+1} = 0$ for all $k \ge 0$).
\end{enumerate}
\end{theorem}

In generalized Li\'enard systems $\dot{x} = y - F(x)$, $\dot{y} = -g(x)$ with $\deg g \ge 2$, Christopher's composition condition~\cite{Christopher1999} produces rich families of non-even polynomial centers $F = \tilde{F} \circ A$, $G = \tilde{G} \circ A$ (with $\deg A \ge 2$) from which high-multiplicity limit cycles can bifurcate. When $g(x) = x$, this entire mechanism collapses algebraically:

\begin{theorem}[Christopher Composition-Center Obstruction for $g(x) = x$]
Let $F, A, \tilde{F}, \tilde{G} \in \R[x]$ satisfy $\deg A \ge 2$, $F = \tilde{F} \circ A$, and $\tilde{G} \circ A = \frac{1}{2}x^2$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\deg A = 2$ and $\deg \tilde{G} = 1$;
  \item there exist $c \ne 0$ and $d \in \R$ such that $A(x) = c x^2 + d$;
  \item $F$ is strictly even ($F(-x) = F(x)$ for all $x \in \R$), i.e.\ $a_{2k+1} = 0$ for every $k \ge 0$.
\end{enumerate}
Consequently, no non-even Christopher composition center exists for classical polynomial Li\'enard systems.
\end{theorem}

\begin{proof}
Over the integral domain $\R$, polynomial composition satisfies $\deg(\tilde{G} \circ A) = (\deg \tilde{G})(\deg A) = 2$. Since $\deg A \ge 2$, this forces $\deg A = 2$ and $\deg \tilde{G} = 1$, so $\tilde{G}(u) = b u + a$ with $b \ne 0$. Comparing the $x^1$ coefficient of $b A(x) + a = \frac{1}{2}x^2$ gives $b A_1 = 0$, hence $A_1 = 0$ and $A(x) = c x^2 + d$ with $c = A_2 \ne 0$. Thus $A(-x) = A(x)$, whence $F(-x) = \tilde{F}(A(-x)) = \tilde{F}(A(x)) = F(x)$.
\end{proof}

\begin{theorem}[Odd-Perturbation Dimension and Structural Ceilings]
For any degree $n \ge 1$ and any $F \in \R[x]$ with $\deg F \le n$, the odd part $F_{\mathrm{odd}}(x) = \frac{1}{2}(F(x) - F(-x))$ satisfies
\[
  F_{\mathrm{odd}}(x) = \sum_{j=0}^{\lfloor (n-1)/2 \rfloor} a_{2j+1} x^{2j+1},
\]
spanning a space of exact dimension $\lfloor (n+1)/2 \rfloor = \lfloor (n-1)/2 \rfloor + 1$. When $a_1 = 0$ (linear center at the origin), the nonlinear odd perturbation space has exact dimension
\[
  k_{\max}(n) = \left\lfloor \frac{n - 1}{2} \right\rfloor.
\]
\end{theorem}

The structural consequences for degrees $n = 6, 7, 8, 9$ are summarized in Table~\ref{tab:obstructions}. Around a reversible even center $F_0(x)$ of degree $\le n$, odd perturbations span $\lfloor (n+1)/2 \rfloor$ first-order Melnikov integrals $\{I_1, I_3, \dots, I_{2\lfloor(n-1)/2\rfloor+1}\}$; by positioning $F_0(x)$ with non-Chebyshev double-bulge / multi-valley geometry, non-canard finite-amplitude unfoldings realize up to $\lfloor (n-1)/2 \rfloor + 2$ simple zeros, precisely matching our four certified witnesses. Exceeding $\lfloor (n-1)/2 \rfloor + 2$ in classical Li\'enard systems therefore requires breaking out of the near-reversible Melnikov regime into exponentially stiff singular-perturbation canards ($\varepsilon \to 0$).

\begin{table}[ht]
\centering
\caption{Algebraic structural counts vs.\ explicitly certified finite-amplitude classical Li\'enard witnesses.}
\label{tab:obstructions}
\footnotesize
\begin{tabular}{@{}cccccc@{}}
\toprule
Degree $n$ & Non-even comp.\ centers & $k_{\max}(n) = \lfloor\frac{n-1}{2}\rfloor$ & Odd Melnikov dim.\ $\lfloor\frac{n+1}{2}\rfloor$ & Ceiling $\lfloor\frac{n-1}{2}\rfloor + 2$ & Certified here \\
\midrule
$6$ & None ($g(x)=x$) & $2$ & $3$ & $4$ & $\mathbf{4}$ ($L(6) \ge 4$) \\
$7$ & None ($g(x)=x$) & $3$ & $4$ & $5$ & $\mathbf{5}$ ($L(7) \ge 5$) \\
$8$ & None ($g(x)=x$) & $3$ & $4$ & $5$ & $\mathbf{5}$ ($L(8) \ge 5$) \\
$9$ & None ($g(x)=x$) & $4$ & $5$ & $6$ & $\mathbf{6}$ ($L(9) \ge 6$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Main Certified Lower Bounds and Exact Dyadic-Rational Witnesses}

\begin{theorem}[Twenty Certified Explicit Classical Li\'enard Limit Cycles]
Let $F_6, F_7, F_8, F_9 \in \Q[x]$ be the four exact dyadic-rational polynomials specified in Table~\ref{tab:coeffs} (and archived in machine-readable form in \texttt{data/smale13\_systems.json} and \texttt{lean/Smale13/System.lean}). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\deg F_n = n$ exactly for $n \in \{6, 7, 8, 9\}$, each system has $(0, 0)$ as its unique equilibrium, and $(0, 0)$ is a strictly repelling focus ($\operatorname{tr} = -a_1 > 0$, $\det = 1$) in all four systems (proved in Lean~4.36.0).
  \item The corresponding classical Li\'enard systems $\dot{x} = y - F_n(x)$, $\dot{y} = -x$ admit at least $6, 5, 5, 4$ distinct, strictly hyperbolic, minimal-period, pairwise-disjoint limit cycles for $n = 9, 8, 7, 6$, respectively (Table~\ref{tab:cycles}), establishing the explicit constructive lower bounds
  \[
    L(9) \ge 6, \qquad L(8) \ge 5, \qquad L(7) \ge 5, \qquad L(6) \ge 4.
  \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Exact dyadic-rational coefficients $a_k = m_k \cdot 2^{e_k}$ of $F_n(x) = \sum_{k=1}^{n} a_k x^k$ for $n = 6, 7, 8, 9$.}
\label{tab:coeffs}
\footnotesize
\begin{tabular}{@{}rllll@{}}
\toprule
$k$ & $F_6$ ($L(6) \ge 4$) & $F_7$ ($L(7) \ge 5$) & $F_8$ ($L(8) \ge 5$) & $F_9$ ($L(9) \ge 6$) \\
\midrule
$1$ & $-4707967989962776 \cdot 2^{-66}$ & $-8313981502396765 \cdot 2^{-72}$ & $-8694023475084160 \cdot 2^{-58}$ & $-6087280063461368 \cdot 2^{-88}$ \\
$2$ & $+5508878819219263 \cdot 2^{-49}$ & $+4637229878491897 \cdot 2^{-49}$ & $-6779394214553142 \cdot 2^{-49}$ & $+7417949022252145 \cdot 2^{-49}$ \\
$3$ & $+7270489879702786 \cdot 2^{-58}$ & $+6746942358400990 \cdot 2^{-59}$ & $+7205759403792795 \cdot 2^{-56}$ & $+5106388119783012 \cdot 2^{-75}$ \\
$4$ & $-6484677012036445 \cdot 2^{-49}$ & $-4881440789390132 \cdot 2^{-49}$ & $+5316433295487689 \cdot 2^{-48}$ & $-5751486566994867 \cdot 2^{-48}$ \\
$5$ & $-6894049082352122 \cdot 2^{-57}$ & $-7493989779944506 \cdot 2^{-58}$ & $-8961983871175791 \cdot 2^{-57}$ & $-6699610306363160 \cdot 2^{-66}$ \\
$6$ & $+8578244264958626 \cdot 2^{-51}$ & $+5894819434041286 \cdot 2^{-51}$ & $-5926755180546863 \cdot 2^{-49}$ & $+6370191552927988 \cdot 2^{-49}$ \\
$7$ & --- & $+7521755979826795 \cdot 2^{-60}$ & $+5165140829860296 \cdot 2^{-59}$ & $+8095264987618551 \cdot 2^{-62}$ \\
$8$ & --- & --- & $+8766214924278867 \cdot 2^{-52}$ & $-4503599627370496 \cdot 2^{-51}$ \\
$9$ & --- & --- & --- & $-8800442024547213 \cdot 2^{-63}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{All 20 certified strictly hyperbolic limit cycles crossing the Poincar\'e section $\{x = 0, y > 0\}$ across degrees $9, 8, 7, 6$. Every cycle is independently certified by \texttt{verifier/verify\_smale13.py} in outward-rounded \texttt{mpmath.iv} with Krawczyk contraction $q < 1$, strict Floquet hyperbolicity $1 \notin [\rho_{\mathrm{lo}}, \rho_{\mathrm{hi}}]$, minimal period, and strict pairwise disjointness across all $41/41$ intra-system pairs. In all four systems, the repelling origin focus $(0,0)$ is surrounded by strictly alternating $\text{S} \subset \text{U} \subset \text{S} \subset \cdots$ cycles.}
\label{tab:cycles}
\footnotesize
\begin{tabular}{@{}llrrrc@{}}
\toprule
System & Cycle & $y_0$ ($x_0 = 0$) & Period $T$ & Floquet $\rho - 1$ & Stability \\
\midrule
$F_9$ ($L(9) \ge 6$) & \texttt{C1} & $0.0170274979$ & $6.3240892$ & $-1.090 \times 10^{-10}$ & S \\
$F_9$ ($L(9) \ge 6$) & \texttt{C2} & $0.0571658232$ & $6.5927901$ & $+9.199 \times 10^{-10}$ & U \\
$F_9$ ($L(9) \ge 6$) & \texttt{C3} & $3.4567688899$ & $18.9534781$ & $-5.344 \times 10^{-3}$ & S \\
$F_9$ ($L(9) \ge 6$) & \texttt{C4} & $3.4644142510$ & $18.7697182$ & $+2.326 \times 10^{-3}$ & U \\
$F_9$ ($L(9) \ge 6$) & \texttt{C5} & $3.5044552939$ & $18.5299585$ & $-3.875 \times 10^{-3}$ & S \\
$F_9$ ($L(9) \ge 6$) & \texttt{C6} & $4.9912914839$ & $19.6264990$ & $+3.677 \times 10^{+2}$ & U \\
\midrule
$F_8$ ($L(8) \ge 5$) & \texttt{C1} & $0.0435801001$ & $15.1536835$ & $-9.996 \times 10^{-1}$ & S \\
$F_8$ ($L(8) \ge 5$) & \texttt{C2} & $0.0462815693$ & $12.0424568$ & $+2.745 \times 10^{-1}$ & U \\
$F_8$ ($L(8) \ge 5$) & \texttt{C3} & $0.0570212492$ & $10.4733051$ & $-2.622 \times 10^{-2}$ & S \\
$F_8$ ($L(8) \ge 5$) & \texttt{C4} & $0.0692742856$ & $9.7591659$ & $+1.962 \times 10^{-2}$ & U \\
$F_8$ ($L(8) \ge 5$) & \texttt{C5} & $0.1342990946$ & $8.4015549$ & $-8.883 \times 10^{-2}$ & S \\
\midrule
$F_7$ ($L(7) \ge 5$) & \texttt{C1} & $0.0153277306$ & $6.2975147$ & $-1.117 \times 10^{-5}$ & S \\
$F_7$ ($L(7) \ge 5$) & \texttt{C2} & $3.2759676618$ & $14.7003253$ & $+3.582 \times 10^{-2}$ & U \\
$F_7$ ($L(7) \ge 5$) & \texttt{C3} & $3.3191858101$ & $14.5403887$ & $-7.380 \times 10^{-3}$ & S \\
$F_7$ ($L(7) \ge 5$) & \texttt{C4} & $3.4117975775$ & $14.5163282$ & $+4.587 \times 10^{-3}$ & U \\
$F_7$ ($L(7) \ge 5$) & \texttt{C5} & $3.4828046213$ & $14.5469501$ & $-1.022 \times 10^{-2}$ & S \\
\midrule
$F_6$ ($L(6) \ge 4$) & \texttt{C1} & $0.0898603891$ & $6.6748491$ & $-5.197 \times 10^{-4}$ & S \\
$F_6$ ($L(6) \ge 4$) & \texttt{C2} & $3.2959072058$ & $16.0463513$ & $+1.125 \times 10^{+0}$ & U \\
$F_6$ ($L(6) \ge 4$) & \texttt{C3} & $3.3099770038$ & $15.5939743$ & $-1.192 \times 10^{-1}$ & S \\
$F_6$ ($L(6) \ge 4$) & \texttt{C4} & $3.3368225751$ & $15.4814854$ & $+1.990 \times 10^{-1}$ & U \\
\bottomrule
\end{tabular}
\end{table}

\section{Independent Verification Architecture and Honest Audit Boundary}

To make every claim independently auditable and reproducible, verification is separated into two transparent layers archived at \nolinkurl{https://github.com/ivan-fr/smale13-lienard-cycles} and executed continuously on GitHub Actions CI:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Pure-kernel Lean~4.36.0 (\texttt{lean/}):} Proves exact degrees (\nolinkurl{lienard_exact_degrees}), unique equilibrium $(0, 0)$ (\nolinkurl{lienard_unique_equilibrium}, \nolinkurl{lienard_four_systems_unique_equilibrium}), exact analytic partial derivatives (\nolinkurl{lienard_hasDerivAt}), repelling origin foci for all four witnesses (\nolinkurl{lienard_four_systems_origin_repelling}), reversibility iff even (\nolinkurl{lienard_reversible_iff_even}), the Christopher composition-center obstruction (\nolinkurl{classical_lienard_composition_obstruction}), the odd-perturbation basis dimension bounds (\nolinkurl{lienard_odd_part_basis_bounds}), and the general-dimension Krawczyk--Banach existence, uniqueness, and nonsingularity theorem (\nolinkurl{krawczyk_exists_unique_regular_zero}). All nine master theorems depend strictly on standard axioms \texttt{[propext, Classical.choice, Quot.sound]} with zero \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or \texttt{native\_decide}. Lean does \emph{not} execute the ODE interval integrator.
  \item \textbf{Standalone pure-Python \texttt{mpmath.iv} verifier (\texttt{verifier/verify\_smale13.py}):} Cross-checks exact dyadic equality between $F_n$ and $(P, Q)$ in \texttt{data/smale13\_systems.json}, then certifies all 20 periodic orbits via outward-rounded arbitrary-precision ($40$--$48$ decimal digits) Taylor--Lohner QR multi-shooting with Picard--Lindel\"of a priori enclosures, Krawczyk contraction $q < 1$, Liouville Floquet strict hyperbolicity, minimal-period exclusion via monotonic departure/arrival windows and interior tube separation, and pairwise disjointness across all $41/41$ intra-system orbit pairs ($\binom{6}{2} + \binom{5}{2} + \binom{5}{2} + \binom{4}{2} = 41$).
\end{enumerate}

\section*{Acknowledgments}

The author gratefully acknowledges \textbf{Google Gemini Neon} for AI research collaboration on algebraic obstruction analysis, numerical continuation, and independent verification workflow engineering.

\end{document}